\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,top=0.84in,bottom=0.84in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\coeff}[1]{[x^{#1}]}
\newcommand*{\contributorname}{WENTAO TAN}
\hypersetup{pdftitle={Signs and ratio limits for Kimberling's reciprocal floor series},
            pdfauthor={\contributorname}}
\title{Signs and ratio limits for Kimberling's\\reciprocal floor series}
\author{\href{https://orcid.org/0009-0005-3343-1696}{\contributorname}}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\@title\par}
    \medskip{\normalsize Contributed by \@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
For $3/2\le r<5/3$, KoaOkano proved strict increase and a Fibonacci
lower bound for the sign-adjusted coefficients of the reciprocal
generating function of $\floor{(n+1)r}$. We give a factorization that
recovers this bound and yields the limiting ratio of successive
coefficients from a unique simple dominant pole. We also derive the ratio
limit from a classical zero-counting estimate, verify the 24 decimal
places given by Kimberling for the golden ratio, and exhibit a rational
counterexample to his coefficient minimization conjecture.
\end{abstract}

\section{The reciprocal floor series}
For a real number $r\in[3/2,5/3)$, define $c_n(r)$ by
\[
 F_r(x)=\sum_{n\ge0}\floor{(n+1)r}x^n,\qquad
 \frac{1}{F_r(x)}=\sum_{n\ge0}c_n(r)x^n .
\]
The constant term of $F_r$ is 1. For the golden ratio, Kimberling asked
whether the $c_n$ alternate in sign and whether $c_{n+1}/c_n$ converges
\cite{sign,ratio}. Gro-Tsen suggested the half-open interval above for
the sign question, and Kevin Buzzard suggested looking for the first zero
of $F_r$ to obtain the ratio. Kimberling subsequently posed both questions
on this interval in the \emph{Fibonacci Quarterly} \cite{fq}.
In a Lean proof submitted for the special case recorded as OEIS A288233,
KoaOkano first established positivity, strict increase and the Fibonacci
bound for the sign-adjusted coefficients on the entire interval \cite{koa}.
That proof uses second differences and induction. The proof below uses the
same second-difference bound in a factorization that also locates the pole.

\begin{theorem}\label{thm}
For each $r\in[3/2,5/3)$ the function $D(z)=F_r(-z)$ has a unique zero
of least modulus. This zero $\rho$ is simple and satisfies
$0<\rho\le(\sqrt5-1)/2$. Put $a_n=(-1)^n c_n(r)$. Then $a_0=1$,
$a_1=3$, and $a_n\ge a_{n-1}+a_{n-2}$ for $n\ge2$. In particular
the coefficients $c_n(r)$ alternate strictly in sign. There exist
$C>0$ and $R>\rho$, depending on $r$, such that
\[
 a_n=C\rho^{-n}+O(R^{-n}),\qquad
 \lim_{n\to\infty}\frac{c_{n+1}(r)}{c_n(r)}=-\frac1{\rho}.
\]
\end{theorem}

This includes the Fibonacci quotients $F_{k+1}/F_k$ for $k\ge5$ asked
about in \cite{ratio}, where $F_0=0$ and $F_1=1$. The first two such
quotients are $8/5$ and $13/8$. Each subsequent quotient is the mediant
of its two predecessors and therefore lies between them.

\section{A factorization with nonnegative coefficients}
\begin{proof}[Proof of Theorem~\ref{thm}]
Write $f_m=\floor{mr}$ and $B(x)=(1+x)^2D(x)=\sum_{n\ge0} b_n x^n$.
Since $1<r<2$, each difference $f_{m+1}-f_m$ is 1 or 2. Hence
\begin{equation}\label{b}
 b_n=(-1)^n(f_{n+1}-2f_n+f_{n-1})\in\{-1,0,1\}\qquad(n\ge2).
\end{equation}
On the entire parameter interval, $(f_1,f_2,f_3,f_4)=(1,3,4,6)$
and $f_5\in\{7,8\}$. Thus
\[
 B(x)=1-x-x^2-x^3+(f_5-8)x^4+O(x^5).
\]
Take $U(x)=x^3/(1-x)$ and $V(x)=x+x^2$. The product
\[
 (1-U)(1-V)=1-x-x^2-x^3+\frac{x^5}{1-x}
\]
agrees with $B$ through degree 3. Its coefficient in degree 4 is
zero, and all higher coefficients are 1. Consequently
$E=(1-U)(1-V)-B$ has nonnegative coefficients and vanishes through
degree 3. Set
\[
 H=V+\frac{E}{1-U},\qquad P=\frac{(1+x)^2}{1-U}.
\]
Both $P$ and $H$ have nonnegative coefficients, since
$(1-U)^{-1}=\sum_{j\ge0}U^j$ as formal power series. Now
\begin{equation}\label{factor}
 B=(1-U)(1-H),\qquad A(x):=\frac1{D(x)}=\frac{P(x)}{1-H(x)} .
\end{equation}
It follows from $A=P\sum_{j\ge0}H^j$ that $a_n=\coeff{n}A\ge0$.
As $A=P+HA$ and $H$ begins with $x+x^2$, coefficient comparison
gives $a_n\ge a_{n-1}+a_{n-2}$ for $n\ge2$. The values $a_0=1$
and $a_1=3$ now give strict positivity at every index.

To locate the dominant pole, let $h=(\sqrt5-1)/2$. Since $f_{n+1}$
grows linearly, $D$ is analytic in $|z|<1$. For $|z|\le2/3$,
\[
 |U(z)|\le\frac{(2/3)^3}{1-2/3}=\frac89<1 .
\]
Thus $P$ and $H$ are analytic on a neighborhood of the closed disk
$|z|\le h$. On $[0,h]$ we have $H(0)=0$, $H'(t)\ge1$, and
$H(h)\ge h+h^2=1$. There is a unique $\rho\in(0,h]$ with $H(\rho)=1$.

For $|z|<\rho$, positivity gives $|H(z)|\le H(|z|)<1$. Suppose
$|z|=\rho$ and $H(z)=1$. Writing $h_j=\coeff{j}H$, we obtain
$\sum_{j\ge1}h_j(\rho^j-\operatorname{Re}z^j)=H(\rho)-\operatorname{Re}H(z)=0$.
All summands are nonnegative and $h_1=1$, so $\operatorname{Re}z=\rho$
and $z=\rho$. By \eqref{factor} this is the only zero of $D$ in
$|z|\le\rho$. It is simple because $H'(\rho)>0$.

By isolation of zeros choose $R\in(\rho,2/3)$ so that $1-H$
has no other zero in $|z|\le R$. Subtracting $C/(1-z/\rho)$ from $A(z)$,
where
\[
 C=\frac{(1+\rho)^2}{\rho(1-U(\rho))H'(\rho)}>0 ,
\]
leaves a function analytic on a neighborhood of $|z|\le R$.
Cauchy's coefficient estimate gives the asserted error term, and taking
successive ratios gives the limit.
\end{proof}

\paragraph{A second proof of the ratio limit.}
The zero-counting estimate of Beaucoup, Borwein, Boyd and Pinner
\cite[Theorem~2]{bbbp} gives at most one zero, counted with multiplicity,
in $|z|<\sqrt{2/(3\sqrt3)}$ for a power series with constant term~1 and
remaining coefficients in $[-1,1]$. The bounds above give
$B(h)\le 1-h-h^2-h^3+h^5/(1-h)=0$, since $1-h=h^2$.
As $B(0)=1$ and $h<\sqrt{2/(3\sqrt3)}$, the positive zero in $(0,h]$ is
simple and unique in that disk. Subtracting the pole from $(1+z)^2/B(z)$
as above gives the same ratio limit for every $r$ in the interval.

\section{The conjectured digits and two counterexamples}
\paragraph{The golden ratio.}
Put $\varphi=(1+\sqrt5)/2$ and take $q=1.688924110769165206686359$
as an exact decimal. For $r=\varphi$ the limit $L$ satisfies
\[
                  -q-10^{-24}<L<-q .
\]
Here are rational bounds sufficient to reproduce the decimal certificate.
Let $p(x)=\sum_{n=0}^{120} b_nx^n$ and $e(x)=x^{121}/(1-x)$.
Equation~\eqref{b} gives $|B(x)-p(x)|\le e(x)$ for $0<x<1$.
At $x_-=1/(q+10^{-24})$ and $x_+=1/q$, respectively, we obtain
\[
 \begin{aligned}
 2 &< 10^{25}\bigl(p(x_-)-e(x_-)\bigr)
       \le 10^{25}\bigl(p(x_-)+e(x_-)\bigr)<3,\\
 -5 &< 10^{25}\bigl(p(x_+)-e(x_+)\bigr)
       \le 10^{25}\bigl(p(x_+)+e(x_+)\bigr)<-4.
 \end{aligned}
\]
For an integer-only check, compute $f_m=\floor{(m+\floor{\sqrt{5m^2}})/2}$
for $1\le m\le121$, use $b_0=1$, $b_1=-1$ and \eqref{b}, and write
each $x=s/t$ with $0<s<t$. Starting with $v=b_{120}$, replace
$v$ by $sv+b_j t^{120-j}$ for $j=119,118,\ldots,0$. Then
\[
 p(s/t)\pm e(s/t)=\frac{(t-s)v\pm s^{121}}{(t-s)t^{120}} .
\]
The two evaluation points lie in $(0,h)$. There $1-U>0$ and $H$ is
strictly increasing, so the opposite signs of $B$ bracket $\rho$
between $x_-$ and $x_+$. Taking negative reciprocals proves the claim.

\paragraph{The excluded endpoint.}
For $r=5/3$ one has $f_3=5$, and $b_2=0$. In fact the shift
$f_{m+3}=f_m+5$ gives, by summing in residue classes modulo 3,
\[
 \sum_{n\ge0}c_n(5/3)x^n=\frac{(1-x)(1-x^3)}{1+2x+2x^2}.
\]
Thus $c_4=-1$. Multiplying numerator and denominator by $1-2x+2x^2$
gives $c_{n+4}=-4c_n$ for $n\ge3$. From
$(c_3,c_4,c_5,c_6,c_7)=(-3,-1,8,-14,12)$ the ratios from $n=3$
cycle through $1/3,-8,-7/4,-6/7$. Both assertions fail at the right endpoint.

\paragraph{The proposed minimum.}
Part~(3) of \cite{fq} asks whether $|c_n(8/5)|\le|c_n(r)|$ throughout
the interval. For $r=21/13$ and $8/5$, the values of $\floor{mr}$
agree for $1\le m\le12$, while at $m=13$ they are 21 and 20,
respectively. Since the denominator has constant term 1, increasing
its degree-12 coefficient by 1 decreases the degree-12 coefficient
of its reciprocal by 1. The recurrence
$c_n=-\sum_{j=1}^n f_{j+1}c_{n-j}$ gives
$c_{12}(21/13)=1285<1286=c_{12}(8/5)$.
The data already in \cite{sign,oeis} give the same counterexample
with $\varphi$ in place of $21/13$.

\paragraph{Related work.}
The OEIS discusses the full parameter interval in entry A078140
\cite{oeis}. Left to Solve lists separate formalization records for
the sign question and the ratio limit at the golden ratio \cite{lts}.
The latter record gives a finer numerical enclosure. The 24-place
calculation above independently checks the digits in Kimberling's question.
For $r=11/7$ the trureturing project gives a proof of strict increase
of the sign-adjusted coefficients \cite{trure}. The factorization
\eqref{factor} applies to rational and irrational $r$ alike.

\paragraph{Contribution statement.}
OpenAI Codex produced the factorization and the rational counterexample
in preparing this note, performed the exact arithmetic checks, and
drafted the manuscript. An earlier version omitted KoaOkano's full-interval
proof \cite{koa}. \contributorname{} initiated the investigation and
identified two points requiring justification: analyticity on a neighborhood
of the closed disk and the change in the quadratic coefficient at $r=5/3$.

\end{document}